\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,indentfirst,microtype}
\usepackage[letterpaper,textwidth=6.14in,textheight=9.02in,centering,headsep=15pt]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,bookmarksnumbered=true,pdfauthor={},pdftitle={Disproof of the conjecture that finite exchange implies full exchange}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Nat}{Nat}
\DeclareMathOperator{\pr}{pr}
\newcommand{\C}{\mathcal C}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}

\newcommand{\wt}{\widetilde}
\newcommand{\PP}{\mathrm{P}}
\title[Finite and countable exchange]{Disproof of the conjecture that finite exchange\\ implies full exchange}
\date{December 31, 2026}
\begin{document}
\begin{abstract}
We answer a question of Crawley and J\'onsson (1964) in the negative by constructing a module with finite exchange which fails countable exchange.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{intro}

Two direct decompositions of a module have isomorphic refinements if one can decompose their summands further and pair off the resulting summands by isomorphisms. A way of comparing the decompositions is to keep one summand of the first and find a complement to it inside the second, taking one submodule from each summand. Does the possibility of doing this for finite decompositions suffice for infinite ones?

In 1962 Crawley \cite[Theorem~1]{C62} proved an exchange theorem for upper continuous modular lattices. The submodule lattice is modular, and intersection with a fixed submodule commutes with unions of chains. In this lattice his theorem gives the following assertion. If
\[
 A=M\oplus N=\bigoplus_{i\in I} A_i
\]
and $M$ is indecomposable of finite length, then for some $j\in I$ there is a decomposition $A_j=B\oplus C$ such that
\[
 A=B\oplus N=M\oplus C\oplus\bigoplus_{i\ne j}A_i.
\]
Thus one can exchange $M$ for a summand of a single $A_j$.

In their 1964 paper Crawley and J\'onsson defined exchange for algebraic systems \cite[Definition~3.1]{CJ}. We give the module formulation. Rings are associative with identity. Modules are unital left modules unless otherwise indicated. Products of maps are read from right to left. A module $M$ has the \emph{$\kappa$-exchange property}, for a cardinal $\kappa$, if, whenever
\begin{equation}\label{dec}
 A=M'\oplus N=\bigoplus_{i\in I} A_i,\qquad M'\simeq M,\qquad |I|\le\kappa,
\end{equation}
there are submodules $B_i\subseteq A_i$ such that
\begin{equation}\label{complement}
 A=M'\oplus\bigoplus_{i\in I}B_i.
\end{equation}
The summand $M'$ in \eqref{complement} must be the given submodule in \eqref{dec}. Exchange for all finite cardinals is called \emph{finite exchange}, exchange for $\aleph_0$ is called \emph{countable exchange}, and exchange for all cardinals is called \emph{full exchange}.

Crawley and J\'onsson proved that two countable decompositions whose factors have countable exchange have centrally isomorphic refinements \cite[Theorem~4.2]{CJ}. Their Theorem~7.1 gives the refinement of any two decompositions provided there is one decomposition into factors with full exchange and countably generated centers. For modules the center is the whole module, so any isomorphism between submodules is central in their sense. On the other hand, $2$-exchange already implies finite exchange \cite[Lemma~3.11]{CJ}. They asked how far this implication extends \cite[pp.~807, 854]{CJ}.

\smallskip
\noindent\textbf{Question.} \emph{Does finite exchange imply full exchange?}
\smallskip

On p.~854 they singled out the case of a countably generated center. For a countably generated module, countable exchange implies full exchange \cite[Lemma~3.12]{CJ}. Indeed, in \eqref{dec} the supports of a countable generating set of $M'$ have countable union $J$. The original projection onto $M'$ restricts to a retraction on $\bigoplus_{j\in J}A_j$. One applies countable exchange there and takes $B_i=A_i$ for $i\notin J$. With a finite generating set this argument shows that finite exchange suffices for finitely generated modules.

Warfield \cite{W} related finite exchange to the endomorphism ring. A module $M$ has finite exchange if and only if $R=\End(M)$ is an exchange ring, i.e., the right module $R_R$ has finite exchange. In Nicholson's formulation \cite{Ni}, for every $x\in R$ one can find an idempotent $e\in Rx$ with $1-e\in R(1-x)$. For infinite families the action on $M$ enters the criterion of Zimmermann-Huisgen and Zimmermann \cite[Proposition~3]{ZZ}, in the form given in \cite[Proposition~1.1]{N07}. A family of endomorphisms is \emph{pointwise finite} if each vector is killed by all but finitely many members. All sums of such families are evaluated pointwise. The criterion asks whether each pointwise finite sum $\sum_i x_i=1$ of the prescribed cardinality admits a sum $\sum_i e_i=1$ of pairwise orthogonal idempotents with $e_i\in Rx_i$. We prove the criterion in Section~\ref{exchange}.

Several affirmative results depend on the idempotents or the monomorphisms of $M$. Nielsen proved that finite exchange implies full exchange when every idempotent of $R$ is central \cite[Theorem~2]{N05}, and implies countable exchange when every injective endomorphism of $M$ is surjective \cite[Theorem~7.2]{N07}. He also proved the full implication for square-free modules, i.e., modules containing no copy of $H\oplus H$ with $H\ne0$ \cite[Theorem~9]{N10}. In a different direction, Breaz \cite[Example~3.18 and Remark~3.19]{B} obtained a negative answer in the opposite category of abelian groups. Coproducts there are direct products of groups. Here the failure occurs in a direct sum of copies of a single module.

Write $\N=\{0,1,\ldots\}$ and $k=\F_2$, the field with two elements.
\begin{theorem}\label{main}
There is a module $M$ over a unital $k$-algebra such that $M$ has finite exchange but fails countable exchange. In fact, there is a split embedding of $M$ into $\bigoplus_{i\ge0}M$ whose image has no complement of the form $\bigoplus_{i\ge0}B_i$ with $B_i$ in the $i$-th copy of $M$. The same module has finite exchange and fails countable exchange in the sense of Crawley and J\'onsson for algebraic systems.
\end{theorem}

The split embedding is given by the endomorphisms in the next theorem.

\begin{samepage}
\begin{theorem}\label{family}
There exist a unital $k$-algebra $D$, a nonzero $D$-module $M$ and a pointwise finite family $(X_i)_{i\in\N}$ in $R=\End_D(M)$ such that
\begin{enumerate}
\item $\sum_{i\ge0}X_i=1$, and $X_i$ has a right inverse for every $i\ge1$.
\item For each $j\in\N$ there is a nonzero $m\in M$ with $X_jm=m$ and $X_i m=0$ for $i\ne j$.
\item For every $0\ne y\in R$, the endomorphism $X_i y$ has a right inverse in $R$ for all sufficiently large $i$.
\end{enumerate}
\end{theorem}

\end{samepage}
An element $c$ of a ring is \emph{regular} if $chc=c$ for some $h$ in the ring. A ring is $\pi$-regular if each element has a regular positive power. We call a simple ring \emph{purely infinite} if each nonzero right ideal contains an idempotent $e$ such that $eR$ is isomorphic to a proper direct summand of itself.

\begin{theorem}\label{ring}
Every module as in Theorem~\ref{family} has the properties in Theorem~\ref{main} and cannot be generated by a countable set. Its endomorphism ring is purely infinite simple and is not $\pi$-regular. It contains a noninjective endomorphism $c$ such that $cy=0$ implies $y=0$ for every endomorphism $y$.
\end{theorem}

Theorem~\ref{ring} places our example outside the countably generated case of \cite[p.~854]{CJ}. The bound in Theorem~\ref{family}(3) depends on $y$. Indeed, for each $i\ge1$ choose $t_i$ with $X_i t_i=1$. Then $1-t_i X_i$ fixes the nonzero vector in (2) for $j=0$, whereas $X_i(1-t_i X_i)=0$.

If $e_j\ne0$ is one of the proposed idempotents, then $X_i e_j$ has a right inverse for all large $i$. Orthogonality forces the left multiplier of $X_i$ to vanish for each such $i$. By Theorem~\ref{family}(2), the intersection of the kernels of the remaining finitely many $X_i$ is nonzero.

In Sections~\ref{systems}--\ref{realization} we start with arbitrary pointwise finite families of linear maps $X_i$, $i\ge1$, and adjoin right inverses one at a time. To decide which equations can be imposed, we vary the upper right blocks of the maps on extensions. On a countable system, if $X_i y$ failed to lift for arbitrarily large $i$ for some nonzero operator $y$, successive variations would give a vector with infinitely many nonzero coordinates in a direct sum. A second finiteness argument shows that each natural operator in the final system depends on only countably many of the adjoined maps. This permits us to impose the equations in Theorem~\ref{family}(3) for the entire endomorphism ring.

\section{Exchange and endomorphisms}\label{exchange}

\begin{lemma}\label{criterion}
Let $M$ be a module and $R=\End(M)$. For any cardinal $\kappa$, $M$ has $\kappa$-exchange if and only if, for every pointwise finite family $(x_i)_{i\in I}$ in $R$ with $|I|\le\kappa$ and $\sum_i x_i=1$, there are pairwise orthogonal idempotents $e_i\in Rx_i$ with $\sum_i e_i=1$.
\end{lemma}
\begin{proof}
Any choice $e_i\in Rx_i$ is pointwise finite since $x_i m=0$ implies $e_i m=0$. Suppose first that $M$ has $\kappa$-exchange. The map
\[
 j\colon M\longrightarrow M^{(I)},\qquad m\longmapsto (x_i m)_{i\in I},
\]
into the direct sum of $I$ copies of $M$ has the summation map as a left inverse. Choose a complement $\bigoplus_i B_i$ to $jM$ with $B_i$ in the $i$-th copy. If $q_i\colon M\to M/B_i$ is the quotient map, then $u=(q_i x_i)_i$ is an isomorphism from $M$ onto $\bigoplus_i M/B_i$, since it is the restriction of the quotient by the complement, composed with $j$. For the coordinate inclusions $\iota_i$ the endomorphisms $e_i=u^{-1}\iota_i q_i x_i$ are the coordinate projections transported by $u$. They have all the required properties.

Conversely identify $M'$ in \eqref{dec} with $M$. Let $p\colon A\to M$ be the projection along $N$, and let $\pi_i\colon A\to A_i$ be the other coordinate projections. Put $x_i=p|_{A_i}\pi_i|_M$. These maps form a pointwise finite family with sum $1$. Choose $e_i=s_i x_i$ as in the lemma and set
\[
 r_i=e_i s_i p|_{A_i},\qquad h=\sum_i r_i\pi_i\colon A\longrightarrow M.
\]
The sum defining $h$ is pointwise finite. We have $h|_M=\sum_i e_i^2=1$ and $e_j h=r_j\pi_j$ by orthogonality. Hence $A=M\oplus\ker h$ and $\ker h=\bigoplus_i\ker r_i$, as desired.
\end{proof}

Ara \cite{Ara} proved that purely infinite simple rings are exchange rings. We give the calculation needed here.

\begin{lemma}\label{finite}
Let $R$ be a unital ring in which for each $0\ne b\in R$ there exist $s,t\in R$ with $sbt=1$. For every finite sum $x_1+\cdots+x_n=1$ in $R$ there are pairwise orthogonal idempotents $g_i\in Rx_i$ with sum $1$.
\end{lemma}
\begin{proof}
First let $x+y=1$. If $xy=0$, then $yx=0$ and $x,y$ are idempotents. Otherwise choose $s,t$ with $sxyt=1$ and put
\[
 d=x+(1-xt)sxy,\qquad e=(t+1-td)d.
\]
Since $xy=yx$, we have $d\in Rx$ and $1-d=(1-(1-xt)sx)y\in Ry$. Also
\[
 dt=xt+(1-xt)sxyt=1,\qquad d(t+1-td)=1+d-d=1.
\]
Thus $e^2=e$, $e\in Rx$ and $1-e=(1-td)(1-d)\in Ry$.

The assertion for one summand is immediate. For the induction step take $e\in Rx_1$ as above, with $f=1-e=s\sum_{j>1}x_j$. If $f=0$, take $g_1=1$ and the other $g_j=0$. Otherwise $fRf$ has the same hypothesis with identity $f$, since $b=fbf\ne0$ and $ubv=1$ imply $(fuf)b(fvf)=f$. Apply induction in $fRf$ to
\[
 f=\sum_{j>1}fsx_j f.
\]
We obtain pairwise orthogonal idempotents $h_j\in(fRf)fsx_jf$ with sum $f$. Write $h_j=r_jx_j f$ with $r_j\in R$ and put $g_j=h_jr_jx_j$ for $j>1$. Then $g_j f=h_j$, $f g_j=g_j$ and
\[
 g_i g_j=g_i f g_j=h_i h_j r_j x_j=\delta_{ij}g_j\qquad(i,j>1),
\]
where $\delta_{ij}$ is the Kronecker delta. Their sum is idempotent, so its complement $g_1=1-\sum_{j>1}g_j$ is an idempotent orthogonal to them. Since $g_1 f=f-\sum_{j>1}h_j=0$, we get $g_1=g_1 e\in Rx_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ring}]
Let $D,M,R$ and $(X_i)$ satisfy Theorem~\ref{family}. For $0\ne y\in R$ choose $i$ and $t\in R$ with $X_i y t=1$. Lemmas~\ref{criterion} and~\ref{finite} give finite exchange.

Consider the split embedding $m\mapsto(X_i m)_{i\ge0}$ of Lemma~\ref{criterion}. A complement of the indicated form would give pairwise orthogonal idempotents $e_i=r_i X_i$ with sum $1$. Fix $j$ with $e_j\ne0$. For all sufficiently large $i>j$ choose $t_i\in R$ with $X_i e_j t_i=1$. Then
\[
 r_i=r_i X_i e_j t_i=e_i e_j t_i=0.
\]
Only finitely many $e_i$ remain. Choose an index outside their support and take the nonzero vector in Theorem~\ref{family}(2) for that index. Every $e_i$ kills it, a contradiction.

For the assertion about algebraic systems, give $M$ the operations $0,+$ and one unary operation for multiplication by each element of $D$. In \cite[\S\S1--3]{CJ} the ambient algebra of this type may have a nonassociative addition with two-sided zero, and the unary operations preserve zero. A direct decomposition identifies it with the finite-support product of the factors, with operations taken coordinatewise. In a finite decomposition \eqref{dec} of this kind, the maps $x_i$ in Lemma~\ref{criterion} are still endomorphisms of the module $M$. Their sum is $1$, by applying $p$ to the expression of each element of $M$ as a sum of its coordinates. The same $h$ is a homomorphism since sums of homomorphisms into $M$ preserve addition and all scalar operations. Again $h|_M=1$ and $e_jh=r_j\pi_j$, so the inverse image of zero is the product of the subalgebras $r_i^{-1}(0)$. In $M\times N$ coordinates we have $h(m,n)=m+h(0,n)$. The map
\[
 (m,n)\longmapsto (m+h(0,n),n)
\]
is an automorphism, with inverse obtained by subtraction in $M$. It fixes $M$ pointwise and takes $h^{-1}(0)$ onto $0\times N$, giving the required decomposition. In the countable example every subalgebra of a copy of $M$ is a submodule. Thus the same embedding disproves countable exchange in this sense as well.

The equation $X_i y t=1$ for each nonzero $y$ implies simplicity of $R$. Choose $t\in R$ with $X_1t=1$ and put $f=1-tX_1$. We have $f\ne0$ since $X_1$ has nonzero kernel. Thus $tR=(tX_1)R$ is a proper direct summand of $R_R$ isomorphic to $R_R$, via multiplication by $t$. If a right ideal contains $b\ne0$, choose $u,v$ with $ubv=1$. It contains the idempotent $bvu$, and multiplication by $bv$ gives an isomorphism $R_R\to (bvu)R$ with inverse multiplication by $u$. This proves pure infiniteness.

Choose $a,b\in R$ with $afb=1$. For $i\ge1$ set
\[
 p_i=t^{i-1}f b,\qquad q_i=a f X_1^{i-1}.
\]
In $q_i p_j$ the powers cancel using $X_1t=1$. If $i>j$ the remaining power of $X_1$ kills $f$ on its right, and if $i<j$ the remaining power of $t$ is killed by $f$ on its left. Thus $q_i p_j=\delta_{ij}1$. The pointwise finite sum
\[
 c=\sum_{i\ge1}p_i X_i
\]
is $D$-linear and $q_i c=X_i$ for $i\ge1$. The vector for $j=0$ in Theorem~\ref{family}(2) belongs to $\ker c$. If $cy=0$, then $X_i y=0$ for all $i\ge1$, so Theorem~\ref{family}(3) gives $y=0$. Repeated cancellation gives the same implication for $c^n$ in place of $c$, for each $n\ge1$. Hence $c^nhc^n=c^n$ would give $hc^n=1$, contradicting $\ker c\ne0$.

Finally suppose that $M$ is countably generated. Choose generators $m_0,m_1,\ldots$ with $m_0\ne0$. Starting with $u_0=1$, choose strictly increasing positive indices $i_n$ such that
\[
 X_{i_n}u_n m_j=0\quad(0\le j\le n),\qquad X_{i_n}u_n s_n=1
\]
for some $s_n\in R$. Indeed, $u_n m_0=m_0$ at each step, so pointwise finiteness and Theorem~\ref{family}(3) allow this choice. Put
\[
 u_{n+1}=u_n-u_n s_n X_{i_n}u_n.
\]
This agrees with $u_n$ on $m_0,\ldots,m_n$, satisfies $X_{i_n}u_{n+1}=0$, and preserves $X_{i_j}u_{n+1}=0$ for $j<n$ since both terms have left factor $u_n$. Every element of $M$ is a finite linear combination of generators. The eventual values of the $u_n$ therefore define a $D$-linear endomorphism fixing $m_0$ and killed on the left by every $X_{i_n}$. This contradicts Theorem~\ref{family}(3).
\end{proof}

\section{Systems of linear maps}\label{systems}

\subsection{Objects and operators}
On a $k$-vector space $V$ take a pointwise finite family $(X_i)_{i\ge1}$ of linear endomorphisms. These are the objects of $\C_\varnothing$. Morphisms are linear maps commuting with all the indicated maps, in the sense that $g(X_i)_V=(X_i)_Wg$ for a morphism $g\colon V\to W$. We often omit the object subscript on a specified map. Write $U$ for the functor taking an object to its underlying vector space. An \emph{operator} is a natural linear transformation $y\colon U\to U$. Thus $gy_V=y_Wg$ for every morphism $g$. For instance, every $X_i$ is an operator, even though the $X_i$ need not commute with one another.

We enlarge the list of specified maps by adjoining maps $T_\alpha$ subject to equations
\begin{equation}\label{relation}
 a_\alpha T_\alpha=1.
\end{equation}
The labels form a well-ordered set $L$. Each $\alpha\in L$ has a countable set $B_\alpha$ of strictly earlier labels such that $B_\xi\subseteq B_\alpha$ whenever $\xi\in B_\alpha$. Here and below countable includes finite. A subset $A$ of $L$ is \emph{closed} if $B_\alpha\subseteq A$ for every $\alpha\in A$. The closure of $S\subseteq L$ is $S\cup\bigcup_{\alpha\in S} B_\alpha$. In particular, the closure of a countable set is countable.

For a closed $A$ the category $\C_A$ has objects as in $\C_\varnothing$ with additional linear endomorphisms $T_\alpha$ of the underlying space for $\alpha\in A$ satisfying \eqref{relation}. The operator $a_\alpha$ is specified on $\C_{B_\alpha}$ and evaluated by forgetting all labels outside $B_\alpha$. This defines the systems recursively along the given order. Only the $X_i$ are required to form a pointwise finite family. Morphisms commute with all specified maps. For $A\subseteq C$ closed, forgetting the extra labels pulls operators on $\C_A$ back to operators on $\C_C$. We use the same notation for a pulled back operator. For an operator $b$, the vector spaces $\ker b_V$ with restricted morphisms form the functor $\ker b$.

Invariant subspaces, quotients by them, arbitrary direct sums and unions of increasing chains of subobjects carry the induced structures. Indeed, for the $X_i$ these assertions follow from pointwise finiteness. At label $\alpha$ the inclusions or quotient maps already commute with $a_\alpha$ by naturality on $B_\alpha$. This gives \eqref{relation} on a subspace or quotient, and on a direct sum or a union one checks the equation on each summand or member. At a limit one retains all the earlier equations. In particular, on a direct sum any operator acts componentwise by naturality for the inclusions.

Put $\kappa_A=\max(\aleph_0,|A|)$. A vector generates a subobject of cardinality at most $\kappa_A$, by taking the span of its images under finite words in the specified maps, including the empty word. Thus operators on $\C_A$ are parametrized by a set. More precisely, choose one representative of each isomorphism class of objects of size at most $\kappa_A$, using structures on subsets of a fixed set of that size. A natural family on the representatives transports to all such small objects, independently of the isomorphisms by naturality. For an arbitrary vector evaluate in a small subobject containing it. Two choices lie in their sum, which is still small. This proves independence and linearity. A morphism takes a small subobject to a small subobject, which proves naturality. The same argument applies to natural maps $\ker b\to U$, since inclusion of an invariant subspace detects whether a vector belongs to the kernel.

\subsection{Upper triangular extensions}\label{blocks}
Let $W,V$ be objects of $\C_A$. An extension of $V$ by $W$ is an object $E$ with underlying space $W\oplus V$ for which inclusion of $W$ and projection onto $V$ are morphisms. Each operator $r$ then has the form
\[
 r_E=\begin{pmatrix}r_W&\partial r\\0&r_V\end{pmatrix}.
\]
The block $\partial r\colon V\to W$ depends on the extension. One may freely prescribe a pointwise finite family $\partial X_i$. Proceeding in order, prescribe any linear maps $H_\alpha\colon V\to\ker(a_\alpha)_W$ and put
\begin{equation}\label{block}
 \partial T_\alpha=H_\alpha-(T_\alpha)_W(\partial a_\alpha)(T_\alpha)_V.
\end{equation}
Indeed, the structure on $B_\alpha$ already determines $\partial a_\alpha$. The remaining equation is
\[
 (a_\alpha)_W\partial T_\alpha+(\partial a_\alpha)(T_\alpha)_V=0.
\]
Since $(a_\alpha)_W(T_\alpha)_W=1$, formula \eqref{block} gives all its solutions, uniquely parametrized by $H_\alpha$. We call the $\partial X_i,H_\alpha$ the free parameters. All zero parameters give the direct sum.

For extensions with ends $W,V$ and $W',V'$, suppose $g\colon W\to W'$ and $h\colon V\to V'$ are morphisms and
\begin{equation}\label{compatible}
 g\partial X_i=\partial'X_i h,\qquad gH_\alpha=H'_\alpha h.
\end{equation}
Then $g\oplus h$ is a morphism. At step $\alpha$, naturality on $B_\alpha$ gives $g\partial a_\alpha=\partial'a_\alpha h$, and \eqref{block} gives the required equality for $T_\alpha$. Consequently $g\partial r=\partial'r h$ for every operator $r$. We shall also use this argument after restriction to a closed set of labels, where \eqref{compatible} need hold only for the retained data.

For any linear $f\colon V\to W$, conjugate the direct sum by $S(w,v)=(w+fv,v)$, using $SrS^{-1}$ for the new action of each specified map. Transport of structure and naturality give
\begin{equation}\label{commutator}
 \partial r=f r_V-r_W f
\end{equation}
for every operator. If $f$ is a morphism on a closed subsystem, the extension there is diagonal, so all its free parameters there are zero.

\subsection{Lifting a vector}\label{liftdef}
Let $K=U$ or $K=\ker b$ for an operator $b$ on the system in use. A natural linear map $q\colon K\to U$ admits a \emph{triangular lift} if there are a fixed object $V$, a vector $v\in V$ and a finite set $F$ of positive integers with the following data.
\begin{enumerate}
\item For each object $W$ and $w\in W$ there is an extension $E(W,w)$ on $W\oplus V$ with $\partial X_j=0$ for $j\notin F$, and a vector
\[
 \eta(W,w)=(c_W(w),v)\in K(E(W,w)),\qquad q_{E(W,w)}\eta(W,w)=(w,0).
\]
\item If $g\colon W\to W'$ is a morphism with $gw=w'$, then $g\oplus1_V$ is a morphism of the extensions taking $\eta(W,w)$ to $\eta(W',w')$.
\end{enumerate}
For instance, on $\C_\varnothing$ the operator $X_i$ admits a triangular lift. Take $V=kv$ with all positive $X_j$ zero, set $\partial X_i(v)=w$ with the other blocks zero, and take $\eta=(0,v)$.

A vector-valued rule $w\mapsto d_W(w)\in W$ natural for pointed objects $(W,w)$ is linear. Indeed, the projections from $W\oplus W$ determine the value at $(w_1,w_2)$ as $(d_W(w_1),d_W(w_2))$. Applying the addition morphism proves additivity, and scalar morphisms give homogeneity. The same proof applies for $w\in\ker b_W$. In particular $c_W(w)$ and, for a specified map $r$ and fixed $z\in V$, the value $(\partial r)z$ are natural and linear in $w$. At $w=0$ the extension is diagonal and $c_W(0)=0$.

We shall compose two extensions as follows. First form $E(W,w)$ as above. For a vector $u$ of $Y=E(W,w)$ chosen naturally in $(W,w)$, form a second extension on $Y\oplus V'$ with fixed $V'$. Require this construction to be natural for morphisms carrying $u$ to the next parameter, with a fixed finite exceptional set for the $X_i$. Thus each $g$ as in (2) induces $(g\oplus1_V)\oplus1_{V'}$. Require the final input vector to be carried to the corresponding input by these maps. In particular, the map $(W,w)\to(0,0)$ induces the projection
\[
 W\oplus V\oplus V'\longrightarrow V\oplus V'.
\]
Its target carries the structure of the second construction evaluated at the first construction on $(0,0)$. It is fixed, as is the image of any naturally chosen input vector. The inclusion of $W$ is a composite of inclusions. Outside the union of the two fixed finite sets the $X_i$ act diagonally relative to $W$ and this quotient. Thus the two extensions give a single extension of the required form whenever the resulting vector satisfies the lifting equation.

From now on we require $a_\alpha$ to admit a triangular lift on $\C_{B_\alpha}$ for each $\alpha$. We say that $y\colon K\to U$ has property $\PP$ if $X_i y$ admits a triangular lift for all sufficiently large positive $i$. The bound on $i$ may depend on $y$.

\section{Extension and descent}\label{ext}

\begin{lemma}\label{transfer}
Let $A\subseteq C$ be closed. Suppose the fixed quotient $V$ of a triangular lift on $\C_A$ embeds in the restriction of an object $\wt V$ of $\C_C$. Then the pulled back map admits a triangular lift on $\C_C$ with the same exceptional set of indices.
\end{lemma}
\begin{proof}
Identify $V$ with its image and choose a linear retraction $\rho\colon\wt V\to V$. For $(W,w)$ in the larger system use its restriction to form the original extension. Extend its free parameters to $\wt V$ by precomposing $\partial X_i$ and $H_\alpha$ for $\alpha\in A$ with $\rho$, setting $H_\alpha=0$ for $\alpha\in C\setminus A$. Formula \eqref{block} gives an extension on $W\oplus\wt V$. By \eqref{compatible}, inclusion of $W\oplus V$ is a morphism on $A$. The old vector therefore belongs to the required domain and still satisfies the lifting equation. The old $H_\alpha$ are natural in the pointed object by solving \eqref{block} for $H_\alpha$. The extended parameters retain this naturality, so \eqref{compatible} proves the second condition of a lift. Precomposition preserves the prescribed zero blocks.
\end{proof}

\begin{lemma}\label{tensor}
If an operator $a$ on $\C_A$ admits a triangular lift, each $W$ embeds naturally in an object $E(W)$ of $\C_A$ with a natural vector space complement. There are natural linear maps $s_W\colon W\to E(W)$ with $a_{E(W)}s_W(w)=(w,0)$.
\end{lemma}
\begin{proof}
Use the data of the lift in Section~\ref{liftdef}. For each specified map $r$ put $D_{r,W}\colon V\times W\to W$ given by $D_{r,W}(z,w)=(\partial r)z$ in $E(W,w)$. This is bilinear by the linearity proved there. On
\[
 E(W)=W\oplus(V\otimes_k W)
\]
let $r$ have diagonal blocks $r_W,r_V\otimes1_W$, zero lower left block, and upper right block $z\otimes w\mapsto D_{r,W}(z,w)$. For every $w$ the map
\[
 J_w\colon E(W,w)\longrightarrow E(W),\qquad (u,z)\longmapsto(u,z\otimes w)
\]
commutes with these maps. The images jointly span $E(W)$, giving pointwise finiteness of the $X_i$. Inductively, $J_w$ is already a morphism on $B_\alpha$ when we check \eqref{relation} at $\alpha$. Hence $a_\alpha T_\alpha$ is the identity on each image and therefore on $E(W)$. This proves that $E(W)$ is an object. For a morphism $g$ the induced map $g\oplus(1_V\otimes g)$ commutes with the displayed blocks by naturality of the lift. It preserves the second summand as a vector space complement. Finally
\[
 s_W(w)=J_w\eta(W,w)=(c_W(w),v\otimes w)
\]
is natural and linear, and applying $a$ gives $J_w(w,0)=(w,0)$.
\end{proof}

\begin{proposition}\label{enlarge}
For closed $A\subseteq C$ there is a functor $F\colon\C_A\to\C_C$ and a natural embedding $j_W\colon W\to (FW)|_A$, where the vertical bar denotes restriction. Every triangular lift on $\C_A$ passes to $\C_C$.
\end{proposition}
\begin{proof}
Order $C$ by its induced well-order and identify it with its order type $\lambda$. Write $\C_\beta$ for the system on the initial segment of labels $\xi<\beta$. We prove the embedding assertion for every target $\beta\le\lambda$ and all closed $A\subseteq\beta$ by induction on $\beta$. The empty target is immediate. Fix $\beta>0$ and assume the assertion for smaller targets. For each $\alpha<\beta$ the fixed quotient in the lift of $a_\alpha$ embeds from $B_\alpha$ into the system on the initial segment $\alpha$, by the induction hypothesis. Lemma~\ref{transfer} therefore gives a lift on $\C_\alpha$. Fix such a lift for each $\alpha<\beta$, uniformly for all input objects.

Starting with $W\in\C_A$, keep its $X_i$ and introduce the labels below $\beta$ in order. At step $\alpha$ we have an object $Y_0$ of $\C_\alpha$ containing the original vector space $W$ with a specified vector space complement. The included $W$ has its original structure on $A\cap\alpha$, and the maps induced by morphisms of the original objects preserve the complements. Initially $Y_0=W$ with zero complement. If $\alpha\in A$, prescribe $T_\alpha$ on $W$ by its original value. This solves \eqref{relation} on $W$ since $B_\alpha\subseteq A\cap\alpha$ and inclusion intertwines $a_\alpha$. For $\alpha\notin A$ there are no prescribed values.

Use Lemma~\ref{tensor} for $a_\alpha$ on $\C_\alpha$ to form $Y_{n+1}=E(Y_n)$ for $n\ge0$. On the complement of $W$ in $Y_0$ use $s_{Y_0}$ for $T_\alpha$ if $\alpha\in A$, and use it on all of $Y_0$ otherwise. For $n\ge1$ define $T_\alpha$ on the new complement of $Y_{n-1}$ in $Y_n$ by $s_{Y_n}$, retaining all previously assigned values. This gives a linear map on $\bigcup_n Y_n$ with values in that union. On each piece $a_\alpha T_\alpha$ is the identity by the construction and naturality for the inclusions. For induced maps $g_n\colon Y_n\to Y'_n$ we have $g_{n+1}s_{Y_n}=s_{Y'_n}g_n$ by Lemma~\ref{tensor}. Each induced morphism respects the old values and the new complements. Thus it intertwines the resulting $T_\alpha$. Adjoin all the new complements to the old complement of $W$.

At a limit take the union. Each previously introduced map is defined on a tail of the chain and the inclusions on that tail intertwine it. The accumulated complement is the direct sum of the successive complements, since every vector enters at a stage and each enlargement splits as vector spaces. The induced maps respect identities and composition at every step, hence also on the union. At $\beta$ we have the desired functor and natural embedding. This completes the induction. The last assertion follows by applying Lemma~\ref{transfer} to the fixed quotient of any lift.
\end{proof}

\begin{lemma}\label{down}
Let $A\subseteq C$ be closed and let $K=U$ or $K=\ker b$ for an operator $b$ on $\C_A$. Suppose $y\colon K\to U$ on $\C_C$ commutes on its domain with every $A$-morphism between restrictions of $C$-objects. Then $y$ comes from a natural linear map on $\C_A$.
\end{lemma}
\begin{proof}
Use $F,j$ from Proposition~\ref{enlarge}. For $W\in\C_A$ let $q\colon (FW)|_A\to Q$ be the quotient by $j_W W$. For $w\in K(W)$ apply the hypothesis to the $A$-morphism $j_Q q$. We obtain
\[
 j_Q q\, y_{FW}(j_W w)=y_{FQ}(j_Q q j_W w)=0.
\]
Since $j_Q$ is injective, $y_{FW}(j_W w)$ lies in $j_W W$. This defines the value on $w$ by taking its preimage under $j_W$. Naturality follows by applying $F$ to each $A$-morphism and using naturality of $j$. For any $C$-object $V$, the $A$-morphism $j_{V|_A}$ intertwines $y_V$ and $y_{F(V|_A)}$ by hypothesis. Thus the pullback is $y$ itself.
\end{proof}

\section{Countable systems}\label{countable}

For this section index the labels by an ordinal $\beta$. The symbol $\C_\gamma$ for $\gamma\le\beta$ again denotes the initial segment with labels $\xi<\gamma$. We prove that on a countable system every nonzero operator has property $\PP$.

\subsection{Maps on kernels}

\begin{lemma}\label{kernel}
Suppose every nonzero operator on a system has property $\PP$ and $b$ admits a triangular lift there. Then every nonzero natural linear map $z\colon\ker b\to U$ has property $\PP$.
\end{lemma}
\begin{proof}
Fix a lift $E(W,w),\eta(W,w)$ of $b$, with quotient $V$ and quotient vector $v$. For $u\in W$ take $w=-b_Wu$ and put
\[
 \xi(W,u)=(u,0)+\eta(W,-b_Wu),\qquad
 d_W(u)=\pr_W z_{E(W,-b_Wu)}(\xi(W,u)),
\]
where $\pr_W$ takes the first vector space coordinate. Applying $b$ to $\xi(W,u)$ gives $(b_Wu,0)+(-b_Wu,0)=0$. Projection to $V$ gives $v\in\ker b_V$. Each morphism $g\colon W\to W'$ induces $g\oplus1_V$ on the indicated extensions, so $d_{W'}(gu)=g d_W(u)$. Thus $d$ is linear by Section~\ref{liftdef}. For $u\in\ker b_W$ the extension is diagonal and $\xi=(u,v)$, whence $d_W(u)=z_W(u)$. In particular $d\ne0$.

For every sufficiently large $i$, a lift of $X_i d$ sends a given $(W,w)$ to an extension $Y$ with input $u\in Y$ satisfying $X_i d_Y(u)=(w,0)$. Next form $E(Y,-b_Yu)$. On $\xi(Y,u)$ the value of $z$ is $(d_Y(u),z_V(v))$ by projection to $V$. For all $i$ outside the fixed exceptional set of the lift of $b$ and the finite support of $z_V(v)$ under the $X_i$, applying $X_i$ gives $((w,0),0)$. Each map $g\colon Y\to Y'$ induced by the first lift sends $u$ to $u'$, hence $-b_Yu$ to $-b_{Y'}u'$. The second lift then induces $g\oplus1_V$, carrying $\xi(Y,u)$ to $\xi(Y',u')$. Section~\ref{liftdef} now gives a triangular lift of $X_i z$.
\end{proof}

\subsection{Variation of a single parameter}\label{variation}
Let $K=U$ or $K=\ker b$ with $b$ defined on $\C_\gamma$, $\gamma\le\beta$, and let $y\colon K\to U$ be natural and linear on $\C_\beta$. For an extension $E$ on $W\oplus V$ with $K(E)=K(W)\oplus K(V)$ and a vector $v\in K(V)$ define $(\partial y)v$ by
\[
 y_E(0,v)=((\partial y)v,y_V(v)).
\]
The second coordinate follows by naturality. We allow two kinds of variation, in separate cases.
\begin{enumerate}
\item On $\C_\beta$ take extensions diagonal on $\C_\gamma$, which gives the required splitting of $K(E)$. Vary just $H_\alpha$ for one $\gamma\le\alpha<\beta$, taking
\begin{equation}\label{rankone}
 H_\alpha(z)=\ell(z)w,\qquad \ell\in V^*,\quad w\in\ker(a_\alpha)_W.
\end{equation}
Here $V^*$ denotes the linear dual. All other free parameters are zero.
\item On $\C_\varnothing$ with $K=U$ the splitting holds for every extension. Take only $\partial X_j(z)=\ell(z)w$ for one $j\ge1$ and $w\in W$, with the other blocks zero.
\end{enumerate}
For fixed $V,v,\ell$ and chosen index, call the rule
\[
 z_W(w)=(\partial y)v
\]
a derivative of $y$. It is a natural linear map $\ker a_\alpha\to U$ in the first case and an operator in the second. Indeed \eqref{compatible} gives naturality for pointed objects and Section~\ref{liftdef} gives linearity.

\begin{lemma}\label{deriv}
If all derivatives of the first kind vanish, $y$ descends to $\C_\gamma$. On the initial system, if all derivatives of the second kind vanish, $y$ is scalar. In either case, if a derivative has property $\PP$, then so does $y$.
\end{lemma}
\begin{proof}
First suppose an extension diagonal on $\C_\gamma$ gives $(\partial y)v\ne0$. Take a basis $\mathcal B$ of $V$. Replace $W$ by the direct sum of copies of $W$ indexed by pairs $(\alpha,h)$ with $\gamma\le\alpha<\beta$ and $h\in\mathcal B$. Define the new $H_\alpha$ on $h$ by placing $H_\alpha(h)$ in the single coordinate $(\alpha,h)$. This lies in the required kernel since $a_\alpha$ acts componentwise on the target. The sum map back to $W$ respects the parameters, so by \eqref{compatible} it takes the new first coordinate of the output to the old one. Some coordinate is nonzero. Projection to it gives precisely \eqref{rankone} with $\ell$ the corresponding coordinate functional. For an arbitrary extension on the initial system use pairs $(j,h)$ and place $(\partial X_j)h$ in the corresponding coordinate. Pointwise finiteness holds on each basis vector and hence on $V$. The sum and projection argument gives a derivative of the second kind. In both cases only the chosen free parameter survives projection. Formula \eqref{block} can still give nonzero blocks at later labels.

If the derivatives vanish, apply this conclusion to conjugation by $S$ in \eqref{commutator} for any $\gamma$-morphism $f\colon V\to W$ between restrictions. Since $fK(V)\subseteq K(W)$, $S$ restricts to the same shear on $K(W)\oplus K(V)$. Thus $0=(\partial y)v=f y_V(v)-y_W(fv)$. Lemma~\ref{down} gives descent. In the initial case conjugate by an arbitrary linear $f$. Commutation with every map from $k$ with all $X_i$ zero ($i\ge1$) forces scalar multiplication by $y_k(1)$.

Finally suppose the derivative $z$ has property $\PP$. For large $i$ lift $X_i z$ at $(W,w)$, obtaining an object $Y$ and input $u$ with $X_i z_Y(u)=(w,0)$. Use $u$ as parameter in the single variation with target $Y$ and source $V$. In the first case $u\in\ker(a_\alpha)_Y$ as required. The input $(0,v)$ belongs to the domain of $y$, and its image is $(z_Y(u),y_V(v))$. For $i$ outside the finite support of $y_V(v)$ and distinct from $j$ in the second case, $X_i$ acts diagonally and gives $((w,0),0)$. The second extension is natural by \eqref{compatible}, and the induced maps fix the input $(0,v)$. Their composite gives the lift of $X_i y$.
\end{proof}

\subsection{An infinite sequence of derivatives}

\begin{lemma}\label{infinite}
There is no sequence of nonzero natural linear maps $y_0,y_1,\ldots$ starting with an operator, each $y_{n+1}$ a derivative of $y_n$, of any of the following forms.
\begin{enumerate}
\item On the initial system all variations are of the second kind, at indices $j_n$.
\item On $\C_{\gamma+1}$ all variations are at $H_\gamma$.
\item On $\C_\beta$ for a limit ordinal $\beta$ the variations are at $H_{\alpha_n}$ with $\alpha_n$ strictly increasing and $\sup_n\alpha_n=\beta$.
\end{enumerate}
In the last two cases the domain of $y_{n+1}$ is $\ker a_{\alpha_n}$, where $\alpha_n=\gamma$ in case~\textup{(2)}.
\end{lemma}
\begin{proof}
Let $V_n,v_n,\ell_n$ be the data defining $y_{n+1}$ from $y_n$. We may arrange that
\begin{equation}\label{witness}
 (y_n)_{V_n}(v_n)\ne0\quad\text{for each }n.
\end{equation}
Indeed take another object and a vector in the domain detecting $y_n\ne0$. Add them to $V_n,v_n$ by direct sum and extend $\ell_n$ by zero on the new summand. The resulting extension splits off this summand. Its inclusion and the projection onto it commute with the parameters by \eqref{compatible}, and the extension on the other summands is unchanged. The new vector therefore gives the same derivative and satisfies \eqref{witness}.

On the vector spaces $L_n=\bigoplus_{r\ge n}V_r$ we construct a structure such that each $L_n=L_{n+1}\oplus V_n$ is the single variation defining the derivative, with free block
\begin{equation}\label{adjacent}
 z\longmapsto\ell_n(z)v_{n+1}\in V_{n+1}\subseteq L_{n+1}.
\end{equation}
In case (1) add this block to $X_{j_n}$ on $V_n$. A vector has finite support and each occupied summand adds at most one index, even if the $j_n$ repeat. In case (2) take the direct sum structure on $\C_\gamma$ and add \eqref{adjacent} to $T_\gamma$ on $V_n$. The value belongs to $\ker(a_\gamma)_{L_{n+1}}$ because $v_{n+1}$ is in the domain of $y_{n+1}$ and the earlier structure is diagonal. The correction term in \eqref{block} is zero.

In case (3) start with diagonal $X_i$. Construct $T_\xi$ in order for $\xi<\beta$, keeping every tail $L_n$ invariant with quotient $L_n/L_{n+1}=V_n$. Before step $\xi$ the structure on $L_n$ is diagonal whenever $\alpha_n\ge\xi$. Take the least $N$ with $\alpha_N>\xi$ and take $T_\xi$ diagonal on $L_N$. If $N>0$, for $n=N-1,\ldots,0$ use \eqref{block} on $L_{n+1}\oplus V_n$, taking $H_\xi$ equal to \eqref{adjacent} if $\alpha_n=\xi$ and zero otherwise. When $\alpha_n=\xi$, the earlier structure on $L_{n+1}$ is diagonal, so $v_{n+1}$ is killed by $(a_\xi)_{L_{n+1}}$. When $\alpha_n>\xi$, the earlier structure on $L_n$ is diagonal, so the correction is zero as well. This proves the induction assertion for the next step. Each step uses only finitely many extensions of an actual direct sum. Limit stages retain the maps already defined.

For $n>0$ in the last two cases, $L_n$ is diagonal on the labels needed by $a_{\alpha_{n-1}}$. Hence the pure $n$-th vector $v_n$ is in the domain of $y_n$ on $L_n$. In all three cases the definition of the derivative gives
\[
 (y_n)_{L_n}(v_n)=
 \big((y_{n+1})_{L_{n+1}}(v_{n+1}),\ (y_n)_{V_n}(v_n)\big).
\]
Iterating to any finite depth shows that the $n$-th coordinate of $(y_0)_{L_0}(v_0)$ is $(y_n)_{V_n}(v_n)$. This contradicts \eqref{witness} and finite support in $L_0$.
\end{proof}

\begin{proposition}\label{small}
On a countable system every nonzero operator has property~$\PP$.
\end{proposition}
\begin{proof}
When choosing derivatives we can restrict $V$ to the subobject generated by $v$ and restrict $\ell$ to it. The inclusion induces a morphism of extensions by \eqref{compatible}, so this gives the same derivative for every target. The source is now countable, and all successive choices can be made from sets.

We argue by induction on the countable order type $\beta$. On the initial system the only nonzero scalar is $1$, which has property $\PP$ by the example in Section~\ref{liftdef}. If a nonzero operator fails $\PP$, Lemma~\ref{deriv} gives a nonzero derivative of the second kind, again failing $\PP$. Repetition contradicts Lemma~\ref{infinite}(1).

Let $\beta=\gamma+1$. A nonzero operator failing $\PP$ cannot descend to $\C_\gamma$ by induction and Proposition~\ref{enlarge}. Lemma~\ref{deriv} gives a nonzero derivative at $H_\gamma$ failing $\PP$. Its domain is $\ker a_\gamma$. On $\C_\gamma$ the map $a_\gamma$ has a lift by Proposition~\ref{enlarge}, so Lemma~\ref{kernel} gives $\PP$ for every nonzero natural map from this kernel to $U$ there. Consequently the derivative cannot descend either. Repeating at the same label contradicts Lemma~\ref{infinite}(2).

For a nonzero limit $\beta$ choose an increasing sequence $\gamma_n$ cofinal in $\beta$. Starting with a nonzero operator failing $\PP$, first take $\gamma=\gamma_0$. After a derivative at $\alpha_{n-1}$ take $\gamma=\max\{\gamma_n,\alpha_{n-1}+1\}<\beta$. The domain at that step comes from $\C_\gamma$, and in the kernel case $a_{\alpha_{n-1}}$ admits a lift there. As above, induction, Lemma~\ref{kernel} and Proposition~\ref{enlarge} rule out descent to $\C_\gamma$. Lemma~\ref{deriv} gives a nonzero derivative at some $\alpha_n\ge\gamma$ still failing $\PP$. This yields the forbidden sequence of Lemma~\ref{infinite}(3).
\end{proof}

\section{Countable dependence}\label{support}

We return to an arbitrary well-ordered label set $L$. Fix an operator $y$ on $\C_L$. For $V\in\C_L$ and $v\in V$, a label $\alpha\in L$ is \emph{active at $(V,v)$} if for some $W$ an extension of $V$ by $W$ with only $H_\alpha$ allowed to be nonzero has $(\partial y)v\ne0$. Here $H_\alpha$ may have arbitrary rank. The blocks $\partial X_i$ are all zero.

\begin{lemma}\label{local}
Only finitely many labels are active at $(V,v)$. Let $D(V,v)$ be their closure. For $V,W\in\C_L$ and a linear map $f\colon V\to W$ which is a morphism on $D(V,v)$, we have
\begin{equation}\label{value}
 f(y_V v)=y_W(fv).
\end{equation}
\end{lemma}
\begin{proof}
For any witness at a single label $\alpha$ we can restrict the target to the subobject generated by the image of $H_\alpha$. Inclusion into the original target respects the parameters, hence preserves the witness by \eqref{compatible}. Thus the targets can be chosen from a set, their cardinalities bounded by $\max(\kappa_L,|V|)$.

Choose one witness $W_\alpha,H_\alpha$ per active label. Take as target the direct sum of the $W_\alpha$, placing each $H_\alpha$ in its own summand. This gives an extension by \eqref{block}. Projection onto any target summand takes $(\partial y)v$ to the corresponding nonzero value by \eqref{compatible}. There can be only finitely many such summands.

If only inactive labels have nonzero free parameters and all $\partial X_i=0$, then $(\partial y)v=0$. Indeed, replace the target by a sum of copies indexed by the inactive labels, putting each parameter in its own copy. Each projection of the output is zero. The sum map to the original target respects the parameters and proves the assertion. Now use the conjugation in \eqref{commutator}. Its parameters on $D(V,v)$ vanish, including the blocks for the $X_i$. The assertion just proved gives \eqref{value}.
\end{proof}

\begin{proposition}\label{global}
Each operator on $\C_L$ is pulled back from an operator on $\C_B$ for some countable closed subset $B\subseteq L$.
\end{proposition}
\begin{proof}
Suppose uncountably many labels are active somewhere. For such a label $\alpha$ consider a witness with source $V_\alpha$, vector $v_\alpha$, target $W_\alpha$ and extension $Z_\alpha$ on $W_\alpha\oplus V_\alpha$, with only $H_\alpha$ allowed to be nonzero. Thus
\begin{equation}\label{nonzero}
 \pr_{W_\alpha} y_{Z_\alpha}(0,v_\alpha)\ne0.
\end{equation}
Restricting the source to the subobject generated by $v_\alpha$ and restricting $H_\alpha$ accordingly preserves \eqref{nonzero} by \eqref{compatible}. Together with the target reduction in Lemma~\ref{local} this bounds both sizes by $\kappa_L$. We now choose one such small witness for each $\alpha$ and a countable closed set $A_\alpha$ containing $\alpha$ and $D(Z_\alpha,(0,v_\alpha))$.

We select distinct $\alpha_0,\alpha_1,\ldots$ such that for $A=\bigcup_n A_{\alpha_n}$ and every finite word $r$ in $X_i$ ($i\ge1$) and $T_\xi$ ($\xi\in A$), including the empty word,
\begin{equation}\label{thinning}
 \bigcup_{n\ge0}\{i\ge1:X_i r v_{\alpha_n}\ne0\}\quad\text{is finite}.
\end{equation}
At step $n$ choose $\alpha_n$ from the remaining uncountable set and discard it from that set. List the words using all $X_i$ and the labels in $\bigcup_{j\le n}A_{\alpha_j}$ in a countable list. For the first $n+1$ words of each of the lists made at steps $0,\ldots,n$, successively thin the remaining set to an uncountable subset on which $\{i\ge1:X_i r v_\alpha\ne0\}$ is constant. This is possible because there are only countably many finite subsets of the positive integers. Every final word occurs in some list and is eventually processed. All subsequent choices then have the same support for that word, and the finitely many earlier choices contribute only a finite set. This proves \eqref{thinning}.

Restrict the selected sources to $A$. In the product of their underlying vector spaces take
\[
 P=\operatorname{span}_k\{(r v_{\alpha_n})_{n\ge0}:r\text{ as in }\eqref{thinning}\},
 \qquad p=(v_{\alpha_n})_{n\ge0}.
\]
The vector $p$ corresponds to the empty word. Coordinatewise action of each specified map preserves $P$ by prepending a letter. Equation \eqref{thinning} gives pointwise finiteness on its generators and hence on $P$. For each $\xi\in A$ the coordinate projections are already morphisms on $B_\xi$ when we check $a_\xi T_\xi=1$. By naturality the equation holds after every projection, and these separate points. This proves $P\in\C_A$.

Use Proposition~\ref{enlarge} on $P$, on the restricted $V_{\alpha_n}$ and on the coordinate projections. We obtain full objects $\wt P,\wt V_n$ and morphisms $f_n\colon\wt P\to\wt V_n$ with $f_n j_P=j_{V_{\alpha_n}}\pi_n$, where $\pi_n$ is the $n$-th coordinate projection of $P$. Thus $f_n p=v_{\alpha_n}$ when the old vectors are identified with their images under the natural embeddings.

Fix $n$ and write $\alpha=\alpha_n$. Extend $H_\alpha$ linearly from $V_\alpha$ to $\wt V_n$ with values in $\ker(a_\alpha)_{W_\alpha}$, for instance by zero on a vector space complement. Keep the full target $W_\alpha$. Let $\wt Z_n$ be the extension with this single free parameter. The map $Z_\alpha\to\wt Z_n$ given by the identity on $W_\alpha$ and the embedding on $V_\alpha$ is a morphism on $A$ by \eqref{compatible}. Since $D(Z_\alpha,(0,v_\alpha))\subseteq A$, equation \eqref{value} for this map preserves the nonzero first coordinate in \eqref{nonzero}.

Precompose the extended parameter with $f_n$. This gives an extension of $\wt P$ by $W_\alpha$ mapping to $\wt Z_n$ by $1\oplus f_n$. This time the map is a full morphism by \eqref{compatible}. The first coordinate of the value at $(0,p)$ is therefore nonzero. Thus every $\alpha_n$ is active at the same $(\wt P,p)$, contrary to Lemma~\ref{local}.

The union of the active labels over all pointed objects is consequently countable. Let $B$ be its closure. Every $B$-morphism between restrictions of full objects commutes with $y$ at each vector by \eqref{value}. Lemma~\ref{down} gives the assertion.
\end{proof}

\section{The module}\label{realization}

\begin{proof}[Proof of Theorem~\ref{family}]
We construct the labels in rounds indexed by the countable ordinals, starting with the empty system. At the beginning of each round consider every countable closed subset $A$ of the earlier labels, every nonzero operator $y$ on $\C_A$ and every integer $i\ge1$. Whenever $X_i y$ admits a triangular lift on $\C_A$, add a new label $\alpha$ with
\[
 B_\alpha=A,\qquad a_\alpha=X_i y,\qquad (X_i y) T_\alpha=1.
\]
Well-order the labels of each round after all preceding rounds. At limits take unions. 

We give the set-theoretic details of the choice. On a countable system a fixed quotient $V$ of a lift can be replaced by the countable subobject generated by $v$. Indeed the inverse image of this subobject under the quotient projection is an invariant subspace containing the input. Restriction retains the equation and naturality. With this quotient, its vector and the finite exceptional set fixed, $c_W(w)$ and all the upper right blocks evaluated on each vector of $V$ are determined by their values on countable objects, by naturality for inclusions. Conversely compatible lift data on countable objects extend by taking any countable subobject containing $w$. The sum of two such subobjects is countable, giving independence. Any vector in the extension lies in an extension of this kind by including its first coordinate in the subobject as well. Thus the defining equations hold on the whole extension, and restriction to a countable subobject and its image checks naturality for any morphism. One can therefore test the lift condition and choose witnesses on sets of representatives.

More explicitly, let $\mathfrak c=2^{\aleph_0}$ and $\mu=2^{\mathfrak c}$. For countably many labels, the structures on countable sets up to isomorphism number at most $\mathfrak c$, by coding the operation tables on subsets of $\N$. The families of values of operators and of lift data on these objects number at most $\mathfrak c^{\mathfrak c}=\mu$. If at most $\mu$ labels have been added, there are at most $\mu^{\aleph_0}=\mu$ countable subsets. Since the first uncountable ordinal $\omega_1$ has cardinality at most $\mu$, one may use a fixed pool of $\mu$ labels per round and well-order the possible codes in advance. This realizes the recursion with sets.

Let $L$ be the union of the rounds and $U$ the underlying vector space functor on $\C_L$. Write $\Nat(U,U)$ for its ring of natural linear endomorphisms under pointwise addition and composition. For every $0\ne y\in\Nat(U,U)$, Proposition~\ref{global} gives a countable closed $A$ and a nonzero operator on $\C_A$ pulling back to $y$. In the induced order on $A$ the dependencies and their lifts are unchanged. Proposition~\ref{small} applies. If $\rho(\alpha)$ denotes the round introducing $\alpha$, then $\delta=\sup_{\alpha\in A}(\rho(\alpha)+1)$ is countable, being a countable union of countable ordinals. All labels in $A$ occur before round $\delta$. For each sufficiently large $i$, round $\delta$ supplies a label $\alpha_i$ with $(X_i y)T_{\alpha_i}=1$. Each $T_{\alpha_i}$ is itself natural because every morphism commutes with it. For $y=1$ the example in Section~\ref{liftdef} already supplies a lift at every positive $i$ in the empty system, so the first round gives all the corresponding right inverses.

Define $X_0=1-\sum_{i\ge1}X_i$. This is a natural operator since the sum is pointwise finite and morphisms intertwine each term. For $j\ge1$ take a one-dimensional object of $\C_\varnothing$ with $X_j=1$ and the other positive $X_i$ zero. For $j=0$ take all the positive $X_i$ zero. Proposition~\ref{enlarge} embeds each of these objects into the restriction of a full object. The image of a basis vector has the values in (2), including the value of $X_0$.

It remains to realize the whole operator ring. Choose a set $\mathcal S$ of representatives of the full objects of size at most $\kappa_L=\max(\aleph_0,|L|)$, one per isomorphism class. Put
\[
 M=\bigoplus_{V\in\mathcal S} U(V).
\]
For each $V$ denote its inclusion and projection by $\iota_V$ and $\pi_V$. Let $D$ be the unital $k$-subalgebra of $\End_k(M)$ generated by the maps $\iota_W g\pi_V$ for all $V,W\in\mathcal S$ and all morphisms $g\colon V\to W$. Give $M$ its natural left $D$-action. We claim that
\[
 \Nat(U,U)\longrightarrow\End_D(M),\qquad y\longmapsto\bigoplus_{V\in\mathcal S}y_V
\]
is a ring isomorphism. Naturality gives commutation with the generators. Conversely a $D$-endomorphism is $k$-linear and commutes with each $\iota_V\pi_V$, so acts separately on the summands. Commutation with the remaining generators says exactly that its blocks are natural on $\mathcal S$. By the small subobject argument in Section~\ref{systems} they extend uniquely to all objects.

The $X_i$ remain pointwise finite on $M$ since each vector uses finitely many summands, and their sum is the identity on each summand. Each vector constructed in the one-dimensional tests generates a full subobject of size at most $\kappa_L$, hence occurs up to isomorphism in $\mathcal S$. This proves (2) and gives $M\ne0$. The ring isomorphism transports the right inverses in (1) and (3).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take the module constructed in Theorem~\ref{family}. The proof of Theorem~\ref{ring} gives finite exchange and shows that the split embedding with coordinates $X_i$ admits no complement as in \eqref{complement}, both for modules and for algebraic systems.
\end{proof}

\medskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address}\enspace\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup

\begin{thebibliography}{ZZ84}
\bibitem[Ara04]{Ara} P. Ara, \emph{The exchange property for purely infinite simple rings}, Proc. Amer. Math. Soc. \textbf{132} (2004), 2543--2547.
\bibitem[Bre26]{B} S. Breaz, \emph{The Krull--Remak--Schmidt--Azumaya theorem for idempotent complete categories}, Appl. Categ. Structures \textbf{34} (2026), Paper No.~48, \href{https://arxiv.org/abs/2503.21216v2}{arXiv:2503.21216v2}.
\bibitem[Cra62]{C62} P. Crawley, \emph{Direct decompositions with finite dimensional factors}, Pacific J. Math. \textbf{12} (1962), 457--468.
\bibitem[CJ64]{CJ} P. Crawley and B. J\'onsson, \emph{Refinements for infinite direct decompositions of algebraic systems}, Pacific J. Math. \textbf{14} (1964), 797--855.
\bibitem[Nie05]{N05} P. P. Nielsen, \emph{Abelian exchange modules}, Comm. Algebra \textbf{33} (2005), 1107--1118.
\bibitem[Nie07]{N07} P. P. Nielsen, \emph{Countable exchange and full exchange rings}, Comm. Algebra \textbf{35} (2007), 3--23.
\bibitem[Nie10]{N10} P. P. Nielsen, \emph{Square-free modules with the exchange property}, J. Algebra \textbf{323} (2010), 1993--2001.
\bibitem[Nic77]{Ni} W. K. Nicholson, \emph{Lifting idempotents and exchange rings}, Trans. Amer. Math. Soc. \textbf{229} (1977), 269--278.
\bibitem[War72]{W} R. B. Warfield, Jr., \emph{Exchange rings and decompositions of modules}, Math. Ann. \textbf{199} (1972), 31--36.
\bibitem[ZZ84]{ZZ} B. Zimmermann-Huisgen and W. Zimmermann, \emph{Classes of modules with the exchange property}, J. Algebra \textbf{88} (1984), 416--434.
\end{thebibliography}
\end{document}